\documentclass[11pt,a4paper]{article}

\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{fancyhdr}
\usepackage{xcolor}
\definecolor{ink}{HTML}{155365}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink}
\hypersetup{
  pdftitle={Root-Free Decision and One-Candidate Factorization of Quadratic Forms Modulo Powers of Two},
  pdfauthor={Benoît Amiaux},
  pdfsubject={Quadratic forms over dyadic rings and their formal verification},
  pdfkeywords={quadratic forms, dyadic rings, decision, factorization, Lean}
}

\setlist{nosep,leftmargin=2em}
\setlist[enumerate]{topsep=0.4em}
\setlist[itemize]{topsep=0.4em}
\newcommand{\topic}[1]{\clearpage\markright{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcounter{algorithm}
\newcounter{rownum}
\newcommand{\step}{\stepcounter{rownum}\textcolor{ink}{\footnotesize\arabic{rownum}} &}
\newcommand{\kw}[1]{\textbf{#1}}
\newcommand{\branch}{\hspace*{1.6em}}
\newcommand{\nested}{\hspace*{3.2em}}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\rep}{\operatorname{rep}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\lean}[1]{\texttt{\small #1}}

\begin{document}
\thispagestyle{empty}
\begin{center}
{\LARGE\bfseries Root-Free Decision and One-Candidate\\[2pt]
Factorization of Quadratic Forms\\[2pt]
Modulo Powers of Two\par}
\medskip
Benoît Amiaux
\end{center}

\begin{abstract}
Can a homogeneous quadratic over $\ZZ/2^w\ZZ$ be written as a product of two linear forms?
We decide this without extracting roots or inverting units. After a common power of two is removed, an odd mixed coefficient determines two polar rows from which we test the entire form. If all mixed coefficients are even, we reduce the
problem to recognizing a square and show why losing one bit in a polar row is harmless.
A second algorithm constructs at most one candidate pair.
For $n$ variables both algorithms take $O(n^2+\log w)$ instructions and $O(1)$ auxiliary
words on a RAM with unit-cost $w$-bit multiplication and $O(\log(n+w))$-bit addresses.
For $n\ge2$ the exact deterministic adaptive query complexity of decision is $n(n+1)/2$
coefficients. Lean proofs cover both algorithms. The RAM bounds are Lean library results outside the Palomar comparison.
\end{abstract}

\section{When does a quadratic split?}

Consider $X^2+4Y^2$ and $X^2+2Y^2$ modulo eight. They agree modulo two. The first splits, since
\[
  X^2+4Y^2=(X+2Y)(X-2Y)\pmod 8.
\]
How can we certify that the second form fails to split without searching for factors?

Fix $n,w\ge1$ and put $R_w=\ZZ/2^w\ZZ$. We say that
\[
  Q=\sum_{i=0}^{n-1}Q_{ii}X_i^2+\sum_{0\le i<j<n}Q_{ij}X_iX_j
\]
\emph{splits} if $Q=LM$ for homogeneous linear forms over $R_w$, allowing zero.
This means $Q_{ii}=L_iM_i$ and $Q_{ij}=L_iM_j+L_jM_i$ for $i<j$. Set $Q_{ji}=Q_{ij}$. Equality is formal. Evaluation recovers the coefficients via
\[
 Q_{ii}=Q(e_i),\qquad Q_{ij}=Q(e_i+e_j)-Q(e_i)-Q(e_j)\quad(i<j).
\]

\begin{theorem}[Root-free decision]\label{thm:decision}
For $n,w\ge1$, Algorithm~\ref{alg:decision} accepts exactly the forms that split over $R_w$.
Apart from scalar tests and scans for powers of two and pivots, it checks at
most one identity of quadratic forms. It extracts no roots and inverts no units.
\end{theorem}

For nonzero $Q$, remove the common power of two. If a mixed coefficient is odd, two polar rows
must determine the whole product. If all are even, completing a square reduces splitting
to a square test at lower or equal precision. We prove these two assertions in turn,
then assemble the test and show how to recover factors when it succeeds. Sections~\ref{sec:query} and~\ref{sec:cost} distinguish how many coefficients must be read from how much work is needed.

\vfill
\noindent\rule{.24\linewidth}{.4pt}\par
{\footnotesize\noindent \textbf{AI disclosure.} AI systems generated the mathematical arguments, algorithmic constructions, Lean formalizations, and manuscript. An AI cross-review checked the root-free criterion, constructor contract, and their Challenge/Lean/manuscript correspondence. Benoît Amiaux initiated and coordinated the project, specified its objectives, organized cross-model reviews, and required machine verification of the formal results. No independent human mathematical review has been conducted. The coordinator does not claim independent derivation or full mathematical understanding of the proofs. The manuscript and Lean development jointly present these results. Literature novelty and historical priority remain unknown.\par}

\topic{The polar identity}
\section{Reduction to a primitive form}\label{sec:content}

For $x\in R_w$, let $\rep(x)$ denote its least nonnegative representative in $[0,2^w)$. Write $\nu(x)$ for the number of trailing zero bits, with $\nu(0)=w$. The \emph{content} $\nu(F)$ is the minimum over all coefficients of $F$, at the current width. We call $F$ primitive if $\nu(F)=0$.

Set $e=\nu(Q)$. If $e=w$, then $Q=X_0\cdot0$. Otherwise put $m=w-e$ and form $P$ over $R_m$ by shifting each coefficient of $Q$ right by $e$. Then $Q$ is a product exactly when $P$ is. Indeed, if $Q=LM\ne0$, write $r=\nu(L)$ and $s=\nu(M)$. Necessarily $r+s<w$. After removing these powers of two the factors have nonzero reductions modulo two, and their product is nonzero over the polynomial ring over $\Ftwo$. Hence $e=r+s$, and the shifted factors give $P$. Conversely, lift any factors of $P$ by representatives and multiply the first by $2^e$. Any lift ambiguity vanishes in $R_w$.

For example, $2(X^2+XY+Y^2)$ modulo four has a nonunit constant factor.
It does not split, since $X^2+XY+Y^2$ vanishes only at the origin over $\Ftwo$.

\section{An odd mixed coefficient}\label{sec:mixed}

For a quadratic $P$ put $B_P(U,V)=P(U+V)-P(U)-P(V)$ and $D_i=B_P(e_i,X)$.
If $P=LM$, its polar rows are linear combinations of just $L$ and $M$.
Can two of them recover the product? Choose $i<j$ with $b=P_{ij}$ odd and set
$a=P_{ii}$, $c=P_{jj}$ and $\Delta=b^2-4ac$. The determinant of the polar block
on these indices is $-\Delta$, a unit.

\begin{lemma}[Polar test]\label{lem:polar}
The form $P$ is a product if and only if $ac$ is even and
\[
 \Delta P=bD_iD_j-aD_j^2-cD_i^2.
\]
\end{lemma}
\begin{proof}
If $P=LM$, then $D_i=L_iM+M_iL$ and likewise for $j$. Substituting these identities on the right, the coefficients of $L^2$ and $M^2$ vanish. The multiplier of $LM$ is $(L_iM_j-L_jM_i)^2=\Delta$. If $a$ and $c$ were both odd, all four pivot entries would be odd, forcing $b$ even.

For sufficiency, set $f(t)=at^2-bt+c$. Choose $t_0=0$ if $c$ is even and $1$ otherwise. Then $f(t_0)$ is even because $ac$ is even. For $1\le k<m$, the values of $f$ at $t$ and $t+2^k$ differ by $2^kf'(t)$ modulo $2^{k+1}$. Since $f'(t)$ is odd, each root modulo $2^k$ lifts uniquely one bit further. Thus a root $t$ exists in $R_m$. Put
\[
 \delta=b-2at,\qquad E=D_j-tD_i,\qquad G=\delta D_i-aE.
\]
For arbitrary $t$, expansion gives
\[
 EG=bD_iD_j-aD_j^2+(at^2-bt)D_i^2.
\]
At a root $at^2-bt=-c$, so the polar identity gives $EG=\Delta P$. Also $\delta^2=\Delta+4af(t)=\Delta$. Thus $(\delta^{-1}E)(\delta^{-1}G)=P$. Only the existence proof needs the root and inverse.
\end{proof}

\paragraph{Why a minor would lose information.}
Modulo two, $b=1$ makes the pivot basis symplectic. Its binary Arf invariant is $ac$, exactly the obstruction in Lemma~\ref{lem:polar}. For a third index $k$, write $u=P_{ik}$, $v=P_{jk}$, and $g=P_{kk}$. Direct expansion gives
\[
\det\begin{pmatrix}2a&b&u\\b&2c&v\\u&v&2g\end{pmatrix}
=2(buv-av^2-cu^2-\Delta g).
\]
The parenthesis is the discrepancy in the $X_k^2$ coefficient of the polar test. A vanishing determinant checks only twice this discrepancy. For instance, $XY+2^{m-1}Z^2$ has the same polarization as $XY$ in $R_m$, but fails the identity.

\topic{The square test}
\section{When all mixed coefficients are even}\label{sec:singular}

Assume every mixed coefficient of the primitive form $P$ is even. Some $a=P_{ii}$ is odd. Define $H(x)=\lfloor\rep(x)/2\rfloor$, interpreted back in the current ring. Set
\[
 C_i=a,\qquad C_k=H(P_{ik})\ (k\ne i),\qquad S=C^2-aP,
\]
where $C=\sum_k C_kX_k$. We have $2C=D_i$, since the mixed entries are even. If $P=LM$, then $2C=L_iM+M_iL$ and $a=L_iM_i$, so
\[
 (M_iL-C)^2=C^2+M_iL(M_iL-2C)=C^2-aP.
\]
Conversely, $S=Z^2$ implies $P=a^{-1}(C+Z)(C-Z)$. This calculation never cancels two. It reduces product recognition to recognizing a formal square.

In the opening examples $C=X$. The two targets $S$ are $4Y^2=(2Y)^2$ and
$6Y^2$, respectively. The second has content one, impossible for a nonzero square.

\paragraph{Removing square content.}
If $S=0$, accept. Otherwise compute $h=\nu(S)$ over all coefficients. A square has $h=2s$ by the content argument of Section~\ref{sec:content}. For even $h$, set $r=m-h$ and $T=S/2^h$ over $R_r$, using exact shifts. A square root of $S$ descends after shifting by $s$. Conversely a root of $T$ lifts by representatives followed by scaling by $2^s$. A primitive square must have an odd diagonal, since a primitive linear form has an odd coordinate.

\paragraph{How much of a root do we need?}
If $r\ge2$, $T=Y^2$ and $Y_j$ is odd, then $B_T(e_j,X)=2Y_jY$. Halving determines
$Y_jY$ only modulo $2^{r-1}$. Fortunately its square is determined exactly.

\begin{lemma}[One-bit precision invariance]\label{lem:precision}
Let $r\geq2$ and let $Y,Z$ be linear forms over $R_r$. If every coefficient of $Y-Z$ is a multiple of $2^{r-1}$, then $Y^2=Z^2$ in $R_r$.
\end{lemma}
\begin{proof}
Write $Y=Z+2^{r-1}W$. The mixed correction in the square expansion has a factor $2^r$, and the final term has a factor $2^{2r-2}$. Since $2r-2\geq r$, both vanish modulo $2^r$.
\end{proof}

\begin{theorem}[Scaled square at reduced precision]\label{thm:square}
Let $T$ over $R_r$ have odd $d=T_{jj}$. Write $K=\sum_k K_kX_k$. For $r=1$ set $K_k=T_{kk}$. For $r\geq2$ set $K_k=H(B_T(e_j,e_k))$. Then
\[
 T\text{ is a square}\quad\Longleftrightarrow\quad \rep(d)\equiv1\pmod8\quad\text{and}\quad K^2=dT.
\]
\end{theorem}
\begin{proof}
First, an odd unit $d$ is a square precisely when its integer representative is
$1\bmod 8$. At widths one and two this means $\rep(d)=1$. At larger widths
necessity follows by squaring any odd integer. Conversely, if $\rep(d)=1+8v$,
then $t^2+t-2v$ has simple root zero modulo two. Lifting as in Lemma~\ref{lem:polar}
gives $(1+2t)^2=d$.

Now suppose $T=Y^2$. Then $d=Y_j^2$. For $r\ge2$, each polar entry is even, so
$2K=2Y_jY$. The difference $K-Y_jY$ is divisible by $2^{r-1}$, and
Lemma~\ref{lem:precision} gives $K^2=dT$. In particular, $B_T(e_j,e_j)=2d$, so $K_j$ may differ from $d$ by $2^{r-1}$.
Lemma~\ref{lem:precision} covers this diagonal entry too. At $r=1$ the polar row vanishes,
but $K_k=Y_k^2=Y_k$ and $d=1$, giving the same identity.

Conversely, if both tests pass, take a unit $u$ with $u^2=d$. Then $(u^{-1}K)^2=T$.
\end{proof}

\noindent
This also explains why the first example splits without being a square.
Testing $T=X^2+4Y^2$ itself gives $d=1$ and $K=X$. Both diagonal entries
are squares and the polar matrix is the same as for $X^2$, yet $K^2\ne dT$.

\topic{Decision}
\section{The coefficient test}\label{sec:decision}

Both existence proofs used roots. The algorithm checks just their hypotheses. Write $F/2^s$
for the exact right shift into the ring of width reduced by $s$. Here $D_i=B_P(e_i,X)$ and $H$ halves an integer representative, rounding down. Choose the first eligible pivot in increasing index order (lexicographic order for pairs).

\medskip
\refstepcounter{algorithm}\label{alg:decision}
\noindent\begin{minipage}{\linewidth}
\hrule\medskip
\textbf{Algorithm \thealgorithm\quad Does $Q$ split?}\par
\smallskip
\textit{Input}\quad The $N=n(n+1)/2$ coefficients of $Q$ over $R_w$.\par
\textit{Output}\quad True if $Q$ splits, false otherwise.\par
\smallskip
\hrule\smallskip
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}r@{\quad}l@{}}
\step $e\gets\nu(Q)$\\
\step \kw{if} $e=w$ \kw{then return} true\\
\step $m\gets w-e$, \quad $P\gets Q/2^e$\\[4pt]
\step \kw{if} some $P_{ij}$ with $i<j$ is odd \kw{then}\\
\step \branch Choose the first such $(i,j)$ and set $(a,b,c)\gets(P_{ii},P_{ij},P_{jj})$\\
\step \branch \kw{if} $ac$ is odd \kw{then return} false\\
\step \branch \kw{return} $(b^2-4ac)P=bD_iD_j-aD_j^2-cD_i^2$\\
\step \kw{end if}\\[4pt]
\step Choose the first $i$ with $P_{ii}$ odd and set $a\gets P_{ii}$\\
\step $C\gets aX_i+\sum_{k\ne i}H(P_{ik})X_k$\\
\step $S\gets C^2-aP$, \quad $h\gets\nu(S)$\\
\step \kw{if} $h=m$ \kw{then return} true\\
\step \kw{if} $h$ is odd \kw{then return} false\\[4pt]
\step $r\gets m-h$, \quad $T\gets S/2^h$\\
\step \kw{if} every $T_{jj}$ is even \kw{then return} false\\
\step Choose the first $j$ with $T_{jj}$ odd and set $d\gets T_{jj}$\\
\step \kw{if} $\rep(d)\not\equiv1\pmod8$ \kw{then return} false\\
\step Set $K_k\gets T_{kk}$ if $r=1$, and $K_k\gets H(B_T(e_j,e_k))$ otherwise\\
\step \kw{return} $K^2=dT$
\end{tabular}
\par\medskip\hrule
\end{minipage}

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
Lines 1--3 preserve splitting by Section~\ref{sec:content}. Lines 4--8 decide the mixed case by
Lemma~\ref{lem:polar}. Otherwise primitivity supplies the pivot in line 9. Lines 10--13
reduce splitting to a square test and remove the zero and odd-content cases.
Lines 14--19 test the remaining primitive form by Theorem~\ref{thm:square}.
Even if a polar entry is odd, $H$ is defined by rounding down, and the final identity
checks every coefficient. Each branch reaches at most one such identity.
\end{proof}

\paragraph{Two changes of precision.}
Over $R_5$, take $Q=2X^2+24Y^2$. Removing content one gives $P=X^2+12Y^2$ over $R_4$. Centering gives $S=4Y^2$. Its content two leaves $T=Y^2$ over $R_2$. The pivot is one and the scaled-square check succeeds. Lifting gives $Z=2Y$, then $Q=2(X+2Y)(X-2Y)$ modulo 32.

\paragraph{Why take the minimum over all coefficients?}
Over $R_3$ the target $4X^2+2XY+4Y^2$ has diagonal minimum two but full minimum one. A decision procedure that discarded two bits before checking divisibility could lose the obstruction. We return to this example in Section~\ref{sec:construction}.

\topic{Coupled lifting}
\section{Constructing the factors}\label{sec:construction}

Both branches now need a root and a unit inverse. We compute a root and the inverse
of its derivative together, evaluating the derivative at the updated point.\par

\begin{lemma}[Coupled Newton iteration]\label{lem:newton}
Let $w\ge1$ and $f(t)=At^2+Bt+C$ over $R_w$ with $B$ odd.
Set $t_0=\rep(C)\bmod2$ and $u_0=1$. Suppose $f(t_0)$ is even.
After $\lceil\log_2w\rceil$ rounds of
\[
 t'=t-uf(t),\qquad u'=u\bigl(2-uf'(t')\bigr),
\]
we have $f(t)=0$ and $uf'(t)=1$. For $w=1$ the seed already suffices.
\end{lemma}
\begin{proof}
Suppose $f(t)$ and $1-uf'(t)$ vanish modulo $2^k$. This holds initially for $k=1$ by compatibility and oddness of $B$. Substituting $t'=t-uf(t)$ gives the exact identity
\[
f(t')=f(t)(1-uf'(t))+Au^2f(t)^2.
\]
Thus the new residual vanishes modulo $2^{\min(2k,w)}$. Since $t'-t$ is divisible by $2^k$, so is $f'(t')-f'(t)=2A(t'-t)$. Hence $1-uf'(t')$ still vanishes modulo $2^k$. Evaluating the inverse update at this new point gives
\[
1-u'f'(t')=(1-uf'(t'))^2.
\]
Both precisions therefore double up to the width cap. After $\lceil\log_2w\rceil$ rounds they reach $w$.
\end{proof}

\noindent
Write $\mathcal N_w(A,B,C)$ for the final pair $(t,u)$. The prescribed rounds
always define a pair, even when the seed condition fails. As in Algorithm~\ref{alg:decision},
choose the first eligible pivot. A tilde denotes lifting by least representatives.

\medskip
\refstepcounter{algorithm}\label{alg:factor}\setcounter{rownum}{0}
\noindent\begin{minipage}{\linewidth}
\hrule\medskip
\textbf{Algorithm \thealgorithm\quad Constructing one candidate}\par
\smallskip
\textit{Input}\quad The coefficients of $Q$ over $R_w$.\par
\textit{Output}\quad Two linear forms with product $Q$, or failure.\par
\smallskip\hrule\smallskip
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}r@{\quad}l@{}}
\step \kw{if} $Q=0$ \kw{then return} $(X_0,0)$\\
\step $e\gets\nu(Q)$, \quad $m\gets w-e$, \quad $P\gets Q/2^e$\\[3pt]
\step \kw{if} some $P_{ij}$ with $i<j$ is odd \kw{then}\\
\step \branch Choose the first such $(i,j)$ and set $(a,b,c)\gets(P_{ii},P_{ij},P_{jj})$\\
\step \branch $(t,u)\gets\mathcal N_m(a,-b,c)$,\quad $L\gets-u(D_j-tD_i)$,\quad $M\gets D_i-aL$\\
\step \kw{else}\\
\step \branch Choose the first $i$ with $a=P_{ii}$ odd and form $C,S$ as in Section~\ref{sec:singular}\\
\step \branch $\alpha\gets$ first component of $\mathcal N_m(0,a,-1)$,\quad $d_0\gets\min_k\nu(S_{kk})$\\
\step \branch \kw{if} $d_0=m$ \kw{then} $Z\gets0$\\
\step \branch \kw{else}\\
\step \nested \kw{if} $d_0$ is odd \kw{then return} failure\\
\step \nested Choose the first $j$ attaining $d_0$ and set $s\gets d_0/2$, \quad $r\gets m-2s$\\
\step \nested Drop the low $2s$ bits of each entry of $S$ to obtain $T$ over $R_r$\\
\step \nested $d\gets T_{jj}$,\quad $q\gets1$\\
\step \nested \kw{if} $r\ge3$ \kw{then} $(t,q)\gets\mathcal N_r(1,1,-2\lfloor\rep(d)/8\rfloor)$\\[4pt]
\step \nested Form $K$ as in Theorem~\ref{thm:square} and set $Z\gets 2^s\widetilde{qK}$ over $R_m$\\
\step \branch \kw{end if}\\
\step \branch $(L,M)\gets(\alpha(C+Z),C-Z)$\\
\step \kw{end if}\\[3pt]
\step \kw{if} $LM\ne P$ \kw{then return} failure\\
\step \kw{return} $(2^e\widetilde L,\widetilde M)$ over $R_w$
\end{tabular}
\par\medskip\hrule
\end{minipage}

\topic{Correctness of the construction}
\begin{theorem}[Factorization]\label{thm:factor}
For $n,w\ge1$, Algorithm~\ref{alg:factor} constructs at most one candidate pair.
It returns factors exactly when $Q$ splits, with $(X_0,0)$ on zero.
\end{theorem}
\begin{proof}
The zero case is immediate. Otherwise line 20 verifies the product before line 21
lifts it as in Section~\ref{sec:content}. For completeness, suppose $P$ splits.

\smallskip
\noindent\textit{Mixed pivot.}
Put $f(t)=at^2-bt+c$, $\delta=b-2at$, $E=D_j-tD_i$ and $G=\delta D_i-aE$.
Lemma~\ref{lem:polar} gives seed compatibility and the polar identity. Under that
identity, the expansion in its proof and $\delta^2=\Delta+4af(t)$ give
\[
 EG=\delta^2P+f(t)(D_i^2-4aP)\qquad\text{for every }t.
\]
At the computed $t$, Lemma~\ref{lem:newton} gives $f(t)=0$ and $(-u)\delta=1$
since $f'(t)=-\delta$. Hence $(L,M)=(-uE,-uG)$ and $LM=P$.

\smallskip
\noindent\textit{Diagonal pivot.}
The first call solves $at-1=0$, so $\alpha=a^{-1}$. By Section~\ref{sec:singular},
$S$ is a square. If $S=0$, line 9 gives a root. Otherwise a root coordinate
of least valuation attains the full content after squaring. Thus
$d_0=\nu(S)=2s<m$ and the shift in line 13 is exact.

For $r\le2$, Theorem~\ref{thm:square} gives $d=1$, so $q^2d=1$.
For $r\ge3$, write $\rep(d)=1+8v$. The polynomial $t^2+t-2v$ has seed zero.
At its computed root, $(1+2t)^2=d$. Working at full width $r$ gives the
inverse derivative $q=(1+2t)^{-1}$ at the same precision, hence again $q^2d=1$.
By Theorem~\ref{thm:square}, $(qK)^2=q^2dT=T$, including the diagonal rule at width one.
Consequently $Z^2=S$ and $LM=a^{-1}(C^2-S)=P$.
\end{proof}

Algorithms~\ref{alg:decision} and~\ref{alg:factor} therefore agree on every input.
The constructor uses at most two coupled calls. Its diagonal minimum examines
$n$ entries of $S$ instead of all $N$. The final product check remains essential.

\paragraph{What can a diagonal scan miss?}
The example from Section~\ref{sec:decision} occurs for
\[
 P=U^2-4X^2-2XY-4Y^2\quad\text{over } R_3.
\]
At the pivot $U$ we have $C=U$. The full content of $S=C^2-P$ is one, so
Algorithm~\ref{alg:decision} rejects immediately at line 13. The constructor sees
$d_0=2$ and shifts to $T=X^2+Y^2$ over $\Ftwo$. Its trial root lifts to $Z=2(X+Y)$.
But $(U+Z)(U-Z)=U^2-4X^2-4Y^2$ has lost the mixed term.
The comparison with $P$ catches exactly that loss.

\paragraph{Three trials.}
Write $(a,b,c)$ for $aX^2+bXY+cY^2$.
\begin{itemize}[itemsep=.4em]
\item \emph{Mixed pivot modulo sixteen.} For $(2,7,3)$ the root $3$ gives
$f'(3)=5$, inverse $u=13$ and $-u=3$. The trial $(X+3Y,2X+Y)$ has the required product.
\item \emph{Diagonal pivot modulo eight.} For $(1,6,0)$ we get $C=X+3Y$,
$S=Y^2$ and $Z=Y$. The trial $(X+4Y,X+2Y)$ succeeds.
\item \emph{Failed trial modulo eight.} For $P=X^2+5Y^2$ we have $S=3Y^2$,
$d=3$ and $v=0$. Thus $(t,q)=(0,1)$ and $Z=3Y$. The product
$X^2+7Y^2$ disagrees with $P$ at $Y^2$, so the check rejects.
\end{itemize}

\topic{Query complexity}
\section{Exact coefficient-query complexity}\label{sec:query}

A query specifies one unordered pair and returns its entire coefficient. A deterministic tree may choose the next pair from earlier answers. Its depth counts queries including repetitions. Computation and internal memory are unrestricted. Write $D(n,w)$ for the least worst-case depth of an exact decision tree.
There are $N=n(n+1)/2$ coefficients. Can an adaptive algorithm ever guarantee that
it skips even one?

\begin{proposition}[Exact depth]\label{prop:depth}
For every $w\geq1$, $D(1,w)=0$ and $D(n,w)=N$ for $n\geq2$. Producing a pair in dimension one takes exactly one query in the worst case.
\end{proposition}
\begin{proof}
Reading the entire triangle once and applying Algorithm~\ref{alg:decision} gives the upper
bound $N$. The lower bound uses sensitivity \cite{buhrman}. Suppose one input
admits, at every position, a change to that coefficient alone which reverses the
answer. A path that skips any such position receives the same answers on the
modified input. Inductively its next query and its final decision stay the same,
a contradiction.

\smallskip
\noindent\emph{One or two variables.}
Every $aX^2$ equals $X(aX)$, so decision needs no queries. Producing the pair
takes one query, since no fixed pair works for both zero and $X^2$.

For two variables take $X^2+XY+Y^2$, which fails to split modulo two.
Setting either diagonal to zero gives a product. Replacing the mixed coefficient
by two gives $(X+Y)^2$, even at width one. Thus all three positions matter.

\smallskip
\noindent\emph{Three or more variables.}
Now start with a split input,
\[
 Q_*=(X_1+X_2)(X_0+X_1+X_2).
\]
Increment any one coefficient by one. It suffices to rule out a product modulo
two. If such a product exists, let $v_i=(L_i,M_i)\in\Ftwo^2$ and $p=(1,1)$.
A diagonal equals one exactly when $v_i=p$. A mixed coefficient is
$\det(v_i,v_j)$ in characteristic two. Before the change the first three indices have
\[
 (Q_{00},Q_{11},Q_{22})=(0,1,1),\qquad
 (Q_{01},Q_{02},Q_{12})=(1,1,0)\pmod 2.
\]
All other entries vanish. Consider the possible positions of the change.
\begin{itemize}[itemsep=.45em]
\item \emph{A diagonal among the first three.}
Changing $Q_{00}$ forces all three vectors to be $p$, contradicting $Q_{01}=1$.
Changing $Q_{11}$ forces $v_1\ne p$ but $\det(v_1,p)=Q_{12}=0$.
Hence $v_1=0$, again impossible. The case of $Q_{22}$ is symmetric.
\item \emph{A mixed entry among the first three.}
We still have $v_1=v_2=p$, forcing $Q_{01}=Q_{02}$ and $Q_{12}=0$.
Every single mixed change breaks one of these equalities.
\item \emph{An entry involving $k\ge3$.}
Changing $Q_{kk}$ forces $v_k=p$ and hence $Q_{0k}=Q_{01}=1$, a contradiction.
For a mixed change at least one of $Q_{1k},Q_{2k}$ stays zero.
Thus $v_k$ is parallel to $p$, and its zero diagonal forces $v_k=0$.
This rules out even a change between two indices outside the first three.
\end{itemize}
All $N$ positions are therefore necessary on this one input.
\end{proof}

The upper bound uses a buffer of $N$ words. Could we keep the running time
quadratic in the dimension while discarding almost everything we read?
We can, by recomputing each coordinate from a fixed number of input entries.

\topic{Execution costs}
\section{Cost of the two programs}\label{sec:cost}

Let $\ell=\lceil\log_2w\rceil$ and $B=n^2+\ell$. The input is already packed in upper-triangular row order, one coefficient per word. Each instruction costs one step, including loads, output stores, arithmetic,
bitwise OR, comparisons, branches and variable shifts. Data shifts take a count
below $w$ from a control register. Multiplication on data words keeps the low $w$ bits. Address arithmetic uses $O(\log(n+w))$-bit control registers.

\begin{theorem}[RAM execution]\label{thm:ram}
For $n,w\geq1$, from the packed initial state both programs reach a first terminal state without faults, preserve the input, and use 25 words of register state (8 data, 16 control and one for the program counter and status), excluding input and output. Decision accepts exactly the split forms. Construction rejects exactly the nonsplit forms and otherwise emits the constructor's ordered coefficient pairs representing factors of $Q$. Decision takes at most $502B$ instructions and performs no output stores. Factorization takes at most $4521B$ instructions and $8N+105n$ input loads. It writes exactly $2n$ words on success and none on rejection.
\end{theorem}

\noindent
Theorem~\ref{thm:ram} is proved in the Lean library. Its instruction semantics and bounds
lie outside the ten statements compared against the Challenge (Appendix~\ref{app:index}).

\paragraph{Finding the content.}
The start address of row $i$ is $i(2n-i+1)/2$. Adding $j-i$ locates a coefficient in constant time. The bitwise OR of a collection has the minimum trailing-zero count of its entries, using the active width as the count for zero. Binary search on the low zero bits costs $O(1+\ell)$ once per aggregate. No per-coefficient valuation loop is needed.

\paragraph{Checking before writing.}
For a mixed cell $k<j$, the coefficient $S_{kj}=2C_kC_j-aP_{kj}$ needs
only two coordinates of $C$. Both can be read from the pivot row. Similarly,
a product check compares $L_kM_j+L_jM_k$ with $P_{kj}$ and discards the four
coordinates. Only the pivot data, scalar parameters, cursors and verdict need
to survive between cells. A constant number of triangular sweeps costs $O(N)$.
Newton contributes at most two scalar calls.

Once all comparisons succeed, a final pass recomputes each pair of output
coordinates in order. This explains both the constant workspace and the absence
of partial output on rejected inputs.

\paragraph{Counting instructions.}
For decision the segment bounds in the formal proof give
\[
\begin{aligned}
 &(18+9n+6N+11\ell) &&\text{initial scan and dispatch}\\
 {}+{}&(44+116n+308N+11\ell) &&\text{active case}\\
 {}+{}&1 &&\text{halt}\\[-2pt]
 {}={}&63+125n+314N+22\ell \le 502B .
\end{aligned}
\]
The inequality uses $1\le n\le n^2$ and $N\le n^2$.
Appendix~\ref{app:formalization} records the model and the scope of the verified bounds.

\paragraph{Dependence on precision.}
In decision the logarithmic terms come from counting trailing zeros in aggregates.
A unit-cost instruction for this operation would give $O(n^2)$ decision time in
that extended model. Our constructor also spends logarithmically many rounds
on Newton iteration in the worst case.

\paragraph{Optimality.}
A deterministic machine reading one coefficient per input load induces a query tree. Construction also decides membership by its success flag. Proposition~\ref{prop:depth} therefore forces $\Omega(n^2)$ time in the worst case for both tasks. This matches the upper bounds when $\log w=O(n^2)$. We have no matching lower bound for the additive $\log w$ term. Nor does the oracle loader's exact depth imply that a constant-workspace program reads each input only once.

\topic{Related work}
\section{Related work and scope}\label{sec:context}
\begingroup
\newcommand{\related}[1]{\par\medskip\noindent\textbf{#1}\enspace}

\noindent\textbf{Quadratic forms.}
Over an odd prime power one recovers a quadratic form from its polarization by
dividing by two. Section~\ref{sec:mixed} shows how that argument loses a bit here.
For semilocal rings see Baeza \cite{baeza} and for lattices see Conway and
Sloane \cite[Ch.~15]{conway}. Over fields of characteristic different from two,
Kronenthal and Lazebnik relate splitting to rank and reduction in the number of
variables \cite{kronenthal}. Even over a field, $XY$ splits although its polar
matrix has rank two. Dubey and Holenstein compute a $p$-adic canonical form for
integral symmetric matrices \cite{dubey}. Over $R_w$, a symmetric representation
$X^\top A X$ forces every mixed coefficient to be even.

\related{Lifting.}
When a mixed pivot is odd, the binary polar block is nonsingular modulo two.
The binary splitting criterion is consistent with lifting residual isometries
over henselian local rings \cite{conrad}. Lemma~\ref{lem:polar} tests whether the
whole polynomial is recovered from that plane. In the other branch the primitive
reduction is a square over $\Ftwo$. Its two factors coincide, so the usual
coprime lifting hypothesis fails. For lifting and recombination over fields
see Lecerf \cite{lecerf}.

\related{Modular factorization.}
Sălăgean studies univariate factorization over $\ZZ/4\ZZ$ and related Galois rings \cite{salagean}. Dwivedi, Mittal, and Saxena give a randomized algorithm for univariate factoring modulo $p^k$ for $k\leq4$ \cite{dms}. Chakrabarti, Dwivedi, and Saxena treat polynomial systems and, as an application, finding a univariate factor of degree $\delta$ for bounded $k+\delta$ \cite{cds}. Matching coefficients of $Q=LM$ gives $2n$ unknowns. The efficiency guarantee in Theorem~1 of \cite{cds} then assumes bounded $2n+w$.

\related{Decision and extraction.}
Scalar quadratic congruences modulo powers of two admit explicit solvability
criteria \cite{dehnavi}. Giesbrecht and Roche separate detecting powers from
computing roots for lacunary polynomials over fields \cite{giesbrecht}.
Here a single scaled square suffices in the singular case.
Krueger's adaptive evaluation queries recover valuation profiles of binary
biquadratic forms \cite{krueger}. Both the oracle and the output differ from
Section~\ref{sec:query}.

\related{Width one.}
Test zero separately. Over $\Ftwo$ dependent nonzero factors coincide and independent ones extend to a dual basis. Thus the split nonzero orbits have representatives $X_0^2$ and, for $n\ge2$, $X_0X_1$. Conversely, invertible substitution preserves splitting. Ganz's isometry algorithm on singleton tuples gives deterministic polynomial bit time for this case and transports the factors \cite{ganzisometry}. This yields no corresponding word or space bound.
The opening example explains why reduction modulo two alone fails at higher widths.

The feature we sought in earlier work was a uniform bound covering both branches,
including zero polarization modulo two, for unrestricted dimension and precision.
Our bound assumes $p=2$ and unit-cost word multiplication. We make no claim for varying
odd primes or moduli with several prime factors.

\related{Affine factors.}
For a polynomial $Q_2+Q_1+Q_0$ with homogeneous parts of degrees $2,1,0$,
apply the test to $Q_2+UQ_1+U^2Q_0$. We allow constant factors, including zero.
Homogenizing two affine factors gives
linear factors in $n+1$ variables, and setting $U=1$ gives the converse.
This observation lies outside the formal statements.

\related{Bounded literature search.}
On 22 December 2026 two AI-assisted searches of web-indexed literature and arXiv examined splitting over fields and local rings, dyadic normal forms, modular factoring, and square tests. We checked selected citations. A longer record of representative queries, comparisons, and access limits appears in the \href{https://github.com/bamiaux/dyadic-rank-one/blob/1e2f7fcaca930a34630265df18b40111e1483bff/docs/literature-search.md}{search record at the frozen public source commit}. Among the works examined, we found no deterministic test for $Q=LM$ over $R_w$ combining all $n,w\geq1$ (including singular and nonprimitive inputs), no root extraction or modular inversion, and $O(n^2+\log w)$ instructions with $O(1)$ auxiliary words in the model of Section~\ref{sec:cost}. This limited search leaves priority open. Scalar square tests, simple-root lifting, and the sensitivity method are classical.

\endgroup

\topic{Verification}
\appendix
\section{Formalization and verification guide}\label{app:formalization}

The Lean development separates the polynomial specification, executable definitions, charged source evaluations, and concrete instruction traces. As in earlier verified factoring work \cite{divason}, bridging representations is part of the proof. The final bridge here concerns two fixed-register RAM programs with $w$-bit data and $O(\log(n+w))$-bit controls. All entries are upper bounds, with $B=n^2+\lceil\log_2 w\rceil$ and $N=n(n+1)/2$. Logical reads belong to the source model, loads to the machine trace.

\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lrrr@{}}
\toprule Execution & Steps & Reads or loads & Words\\
\midrule
Decision, source & $362B$ & $3+4n+10N$ & 37\\
Construction, source & $550B$ & $5+14n+13N$ & 58\\
Decision, RAM & $502B$ & $502B$ & 25\\
Construction, RAM & $4521B$ & $8N+105n$ & 25\\
\bottomrule
\end{tabular}
\end{center}

\noindent
For RAM decision we use the elementary bound of one input load per instruction.
The construction bound counts loads separately.

\paragraph{Storage.}
Eight data registers hold $w$ bits each. Sixteen control registers are bounded by $\max(8192,2^{2\lceil\log_2(n+w+2)\rceil+2})$. One control word packs the program counter and status. The total is $O(w+\log n)$ auxiliary bits, even when controls are wider than data. Immutable input, fixed code, and the output stream are excluded. The model charges indexed memory operations, including instructions used to compute addresses. It gives no bound on bit operations, Lean list traversal time, or compiled heap allocation.

\paragraph{Stopping and output.}
Both runs take at least one step. Every strict prefix is running and the first
terminal state is absorbing. Decision leaves the output untouched. Construction
either rejects with no stores or writes the $n$ ordered coefficient pairs.

\paragraph{What the comparison verifies.}
The public Challenge states the mathematical interface. The Solution supplies
proofs and a definition of \lean{constructiveRankOneDecision}.
Its specification \lean{RankOneDecisionSpec} fixes the canonical output on zero
and requires a valid pair exactly on split inputs for $n,w\ge1$.
Other successful pairs need not be unique. This interface alone implies neither
the one-candidate strategy nor its cost. Appendix~\ref{app:index} distinguishes
the compared statements from additional library results.

\paragraph{The coefficient model.}
The formal input type uses $\Sym^2(\operatorname{Fin} n)$, written
\lean{Sym2 (Fin n)}, for unordered pairs with repetition.
The predicate is \lean{IsFormalRankOne}. For the query upper bound the Lean tree
buffers the coefficients and applies the noncomputable \lean{rankOneDecisionFunction}.
The mathematical proof uses Algorithm~\ref{alg:decision} on the same buffer.
Both give the same answer because they decide the same predicate.

\paragraph{Reproducibility.}
Commit \href{https://github.com/bamiaux/dyadic-rank-one/tree/1e2f7fcaca930a34630265df18b40111e1483bff}{\lean{1e2f7fcaca930a34630265df18b40111e1483bff}} (\mbox{Palomar}~\cite{palomar})\newline
pins Lean~4.37.0 and \href{https://github.com/leanprover-community/mathlib4/commit/b19a33db3379b26e9dd8e640ee93c4f0548fca0a}{Mathlib 4.37.0}.
The audit in \href{https://github.com/bamiaux/dyadic-rank-one/blob/1e2f7fcaca930a34630265df18b40111e1483bff/AxiomAudit.lean}{\lean{AxiomAudit.lean}} covers all ten Comparator theorems and both RAM contracts in Theorem~\ref{thm:ram}, among other results. The audited axiom dependencies
are confined to \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.

\topic{Proof index}
\section{Proof index and source correspondence}\label{app:index}

The ten compared theorems below are in Comparator order. Names are relative to
\lean{Dyadic.RankOne} unless qualified. The comparison also includes the supplied definition described in Appendix~\ref{app:formalization}.

\begin{enumerate}[itemsep=.33em]
\item \lean{qStar\_isFormalRankOne}: the product witness of the query lower-bound proof works in any dimension and width, omitting variables beyond the available indices.
\item \lean{rankOneDecisionLowerBound}: for $n\geq3,w\geq1$, every correct deterministic adaptive decision tree queries at least $N$ distinct positions on that same input.
\item \lean{QueryTree.queriedCoordinates\_eq\_of\_eq\_on\_queried}: for an arbitrary query tree, agreement on positions queried on one input preserves the entire ordered query list, including repeats.
\item \lean{rankOneDecisionDepthOptimal}: for $n\geq2,w\geq1$, a correct decision tree of worst-case depth $N$ exists and every correct tree has at least that depth.
\item \lean{rankOneDecisionDepth\_one}: for $n=1,w\geq1$, a correct depth-zero decision tree exists. It always answers yes.
\item \lean{rankOneConstructiveQueryDepthOptimal}: in dimension one at positive width, one query suffices to construct factors with coefficient pair $(1,0)$ representing $(X_0,0)$ on zero. Every correct constructor needs at least one query in the worst case, even without that convention.
\item \lean{coupledNewton\_iteration\_contract}: at width $w\geq1$, let $f(t)=At^2+Bt+C$ with $B$ odd. Start $t$ at the low bit of $C$ and $u$ at one. If $f(t)$ is initially even, after $\lceil\log_2w\rceil$ coupled rounds, $f(t)=0$ and $uf'(t)=1$. The inverse update evaluates $f'$ at the updated $t$.
\item \lean{rootFreeCriterion\_iff}: the transparent coefficient test in the Challenge accepts exactly the formally rank-one forms. It does not compute roots, inverses, or factors.
\item \lean{constructiveRankOneDecision\_spec}: the supplied constructor is correct on every positive-width, positive-dimensional input and returns the canonical pair $(X_0,0)$ on zero.
\item \lean{rootFreeCriterion\_agrees}: the direct test's Boolean result agrees on every input with whether the supplied constructor returns factors.
\end{enumerate}

\paragraph{Additional library results.}
Item 8 corresponds to Theorem~\ref{thm:decision}, item 9 to Theorem~\ref{thm:factor} and item 10 to their agreement. Item 7 gives Lemma~\ref{lem:newton}, and items 1--6 support Proposition~\ref{prop:depth}.

\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Result & Lean declaration\\
\midrule
Theorem~\ref{thm:decision} & \lean{decideRankOne\_iff}, \lean{decideRankOne\_eq\_isSome}\\
 & \lean{rootFreeSpec\_test\_eq\_decideRankOne}\\[3pt]
Lemma~\ref{lem:polar} & \lean{RootFree.crossTest\_iff}\\[3pt]
Lemma~\ref{lem:precision} & \lean{formalSquare\_eq\_of\_highBit}\\[3pt]
Theorem~\ref{thm:square} & \lean{RootFree.squarePivot\_iff}, \lean{RootFree.primitiveSquare\_iff}\\
& \lean{RootFree.squareTest\_iff}\\[3pt]
Theorem~\ref{thm:factor} & \lean{factorRankOne?\_sound}, \lean{factorRankOne?\_zero}\\
 & \lean{factorRankOne?\_complete\_of\_factorization}\\
 & \lean{factorRankOne?\_isSome\_iff}\\[3pt]
Theorem~\ref{thm:ram} & \lean{Dyadic.RamRootFree.ramRootFree\_correct}\\
 & \lean{ramSolver\_end\_to\_end}\\
\bottomrule
\end{tabular*}
\end{center}
The RAM contracts and several helper statements used above are library results beyond the ten Comparator roots. The complete claim crosswalk is available at the \href{https://github.com/bamiaux/dyadic-rank-one/blob/1e2f7fcaca930a34630265df18b40111e1483bff/docs/claims-and-costs.md}{frozen public source commit}.

\topic{References}
\end{document}